\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Sharp Error Rates for Approximate Catalytic Majorization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title[Approximate catalytic majorization]{Sharp Error Rates for Approximate Catalytic Majorization}
\author{Luca Blanchi}
\date{December 16, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Given finite probability vectors $p$ and $q$ with distinct spectra, how little can an $n$-dimensional catalyst change if $p$ must be transformed exactly into $q$ by majorization? We measure the change in total variation and require a product output. If $H(p)<H(q)$, we determine the decay exponent from the nearest intersections of the R\'enyi entropy curves on either side of order one, including tangencies. If $H(p)\ge H(q)$, the minimum change is asymptotic to $C/(\log n)^k$, where $k$ is the first order at which the moments of the information content differ. We compute $C$ and identify the limiting distribution of the rescaled information content of every asymptotically optimal catalyst. Both results follow from a convolution formula for the majorization deficit.
\end{abstract}
\maketitle

\section{The cost of returning a catalyst}

Write \(p \succ q\) if the sum of the \(j\) largest entries of \(p\) is at least the corresponding sum for \(q\) for every \(j\), padding with zeros as needed. A catalyst is a probability vector \(x\) for which \(p \otimes x \succ q \otimes x\). How does the dimension of the catalyst limit the accuracy with which it can be returned?

Let \(\Delta_{n}\) be the probability simplex on \(n\) points. We study
\[
  E_{n}(p,q) = \inf\{\operatorname{TV}(x,y):x,y \in \Delta_{n},\quad p \otimes x \succ q \otimes y\},
\]
where \(\operatorname{TV}(x,y) = \left\| {x - y} \right\|_{1}/2\) and \(\inf\varnothing = \infty\). The output on the first factor is exactly \(q\) and the output factors are independent. Throughout, \(p,q\) have common finite length \(m\) and distinct decreasing rearrangements. We use natural logarithms and omit zero entries from information moments. Put
\[
  M_{j}(p) = \sum_{i}p_{i}\left( - \log p_{i} \right)^{j},\quad H = M_{1},\quad V = M_{2} - H^{2}.
\]
For \(\alpha > 0\) let \(H_{\alpha}(p) = \log(\sum_{i}p_{i}^{\alpha})/(1 - \alpha)\), with \(H_{1} = H\) by continuity.

When \(H(p)<H(q)\), Brand\~ao et al.~\cite[Theorem 23, (G22)]{brandao} and Gour et al.~\cite[Theorem 69]{ref4} give a joint error of \(\exp(-\Omega(\sqrt{\log n}))\). Their cyclic construction already gives a power bound by large deviations, as we explain in Section~\ref{sec:deficit}. The optimal exponent depends on how far the strict entropy inequality extends in each direction.

\begin{theorem}\label{thm:rate}
Suppose \(H(p) < H(q)\). Let \(\alpha_{-}\) and \(\alpha_{+}\) be the nearest orders below and above one, respectively, in \((0,\infty)\) at which the Rényi entropies agree. Set
\[
  b = \alpha_{-}/\left( 1 - \alpha_{-} \right),\quad a = \alpha_{+}/\left( \alpha_{+} - 1 \right),
\]
assigning zero to a term whose intersection is absent. Then
\[
  \lim\limits_{n \rightarrow \infty}\left( - \log E_{n}(p,q) \right)/\left( \log n \right) = 1/(a + b),
\]
with \(- \log 0 = 1/0 = \infty\). A tangency counts as an intersection.
\end{theorem}

For example, write \(P(z)=(1-2z)(1-4z)^2(2-3z)^2=\sum_j c_jz^j\).
Take \(c_j\) copies of \(2^{-j}\) in \(p\) when \(c_j>0\), and \(-c_j\) copies in \(q\) when \(c_j<0\). Since \(P(1/2)=0\), both lists have the same mass \(M\). Normalize and pad with zeros. Then
\[
 \sum_i p_i^\alpha-\sum_i q_i^\alpha=M^{-\alpha}P(2^{-\alpha}).
\]
The simple zero at one gives \(H(p)<H(q)\). The curves touch at \(\alpha_-=\log(3/2)/\log 2\) and \(\alpha_+=2\). Although \(H_\alpha(p)\le H_\alpha(q)\) at every positive order, the exponent is only \((1-\alpha_-)/(2-\alpha_-)\approx0.293305\).

For \(H(p)\ge H(q)\) the error decays on a logarithmic scale. For uniform \(p\) and pure \(q\), Ng et al.~\cite[Eq.~(3)]{ref5} found the exact cost \((m-1)/(1+(m-1)j)\) at \(n=m^j\). Its leading term is \((\log m)/\log n\). At equal entropy even the power of \(\log n\) depends on the pair. Let \(I_v=-\log v_i\) for \(i\) drawn from \(v\).

\begin{theorem}\label{thm:log}
Suppose \(H(p) \geq H(q)\). Let \(k\) be the least positive integer with \(\Delta = M_{k}(p) - M_{k}(q) \neq 0\). Put \(r = k - 1\), \(s = \operatorname{sgn}\Delta\) and choose \(a,b \in \{ 0,1\}\) with \(( - 1)^{b} = s\) and \(r - a - b = 2d\) for an integer \(d \geq 0\). Then \((\log n)^k E_n(p,q)\to C=|\Delta|/(kB)\), where
\[
 B=\frac{d!(d+a+b)!(d+a)!(d+b)!}{r!(r+1)!}.
\]
For every feasible sequence of cost \(\left( C + o(1) \right)/\left( \log n \right)^{k}\), the law of \(\frac{- \log x_{i}}{\log n}\) under \(i \sim x\) converges weakly to a common probability law on \(\lbrack 0,1\rbrack\). It is uniform for \(r = 0\) and has the density given in Section~\ref{sub:density} for \(r \geq 1\). The same holds for \(y\).
\end{theorem}

The law of the information content determines the spectrum. An atom of mass \(w\) at \(t\) accounts for \(w\exp(t)\) entries. Finite support thus ensures that \(k\) exists. For \(k=1,2\) we get \(C = H(p) - H(q)\) and \(C = \left| {V(p) - V(q)} \right|\), respectively. For \(k=2\) the limiting density is \(2(1-u)\) for \(\Delta>0\) and \(2u\) otherwise. For \(k = 3\) we obtain \(4|\Delta|\) for positive \(\Delta\) and \(2|\Delta|\) for negative \(\Delta\). For related uses of variance in correlated catalysis and of higher moments as majorization monotones see \cite{ref6,ref7}.

Every order occurs even for equal support sizes. Repeat the construction after Theorem~\ref{thm:rate} with \((1-z)(1-2z)^k\). The zeros at one and at \(1/2\) give equal lengths and equal masses. After common normalization, the power-sum difference has a zero of order \(k\) at \(\alpha = 1\) by substitution of \(z = 2^{- \alpha}\). Interchange the spectra if necessary.

\section{The majorization deficit}\label{sec:deficit}

For a finite or countable probability vector \(v\) put
\[
  G_{v}(t) = \sum_{i}\left( v_{i} - \exp( - t) \right)_{+},\quad\mu_{v} = \sum_{v_{i} > 0}v_{i}\delta_{- \log v_{i}}.
\]
If \(S_{j}(v)\) is the sum of the \(j\) largest entries, then
\[
  G_{v}(t) = \sup\limits_{j \geq 0}\{ S_{j}(v) - j\exp( - t)\},\quad S_{j}(v) = \inf\limits_{t}\{ G_{v}(t) + j\exp( - t)\}.
\]
A threshold between consecutive entries gives equality, with a limit at zero if needed. Thus majorization is pointwise comparison of the functions \(G\). Factoring out each \(x_{i}\) gives \(G_{v \otimes x} = G_{v} \ast \mu_{x}\). Equivalently, \(G_{v}\) is the distribution function of \(I_{v} + Z\), where \(I_{v}\) has law \(\mu_{v}\) and \(Z\) is an independent standard exponential.

Put \(J = G_{p} - G_{q}\). It vanishes for \(t \leq 0\) and \(\left| {J(t)} \right| \leq m\exp( - t)\) for \(t \geq 0\). Integrating first for \(\text{Re }u > 0\) and continuing analytically gives
\[
  \Phi(u) = \int_{\mathbb{R}}\exp( - ut)J(t)dt = \frac{\sum_{i}p_{i}^{1 + u} - \sum_{i}q_{i}^{1 + u}}{u(1 + u)}\quad\left( \text{Re }u > - 1 \right),
\]
with \(\Phi(0) = H(q) - H(p)\). Distinct spectra imply \(\Phi\) is not identically zero.

Define \(D_{n} = \min\limits_{x \in \Delta_{n}}\sup\limits_{t}\left( - \left( J \ast \mu_{x} \right)(t) \right)\). By \cite[Proposition 5]{ref8}, the total variation distance from \(w\) to the vectors majorized by \(v\) is \(\max\limits_{j}\left( S_{j}(w) - S_{j}(v) \right)\) for finite vectors of equal length. The two threshold formulas identify this maximum with \(\sup\limits_{t}\left( G_{w}(t) - G_{v}(t) \right)\). Hence
\[
  D_{n} \leq E_{n} \leq D_{\left\lfloor {n/m} \right\rfloor}\quad(n \geq m).
\]
Indeed, \(q \otimes y\) approximates \(q \otimes x\) at cost \(\operatorname{TV}(x,y)\). Conversely, for \(z\) of length \(\left\lfloor {n/m} \right\rfloor\), let \(w\) be closest to \(q \otimes z\) among vectors majorized by \(p \otimes z\). Take \(x = q \otimes z\) and \(y = w\), padding with zeros. Tensoring preserves majorization, so \(p \otimes q \otimes z \succ q \otimes w\).

\subsection{A power bound from tensor products}
Suppose \(H(p)<t<H(q)\). The largest \(\lfloor e^{Nt}\rfloor\) entries of \(p^{\otimes N}\) have total mass \(1-O(e^{-cN})\) for some \(c>0\). Indeed, they include all entries at least \(e^{-Nt}\), and the sum of \(N\) independent copies of \(I_p\) exceeds \(Nt\) with exponentially small probability by boundedness. The corresponding entries of \(q^{\otimes N}\) have exponentially small total mass. Choose \(t<t'<H(q)\) and split at \(e^{-Nt'}\), using concentration above this threshold and the bound \(e^{N(t-t')}\) below it.

Thus every partial-sum deficit is exponentially small, using the estimate for \(q\) up to the cut and that for \(p\) thereafter. In the cyclic catalyst of \cite[(G26)]{brandao},
\[
 x=\frac1N\bigoplus_{j=0}^{N-1}p^{\otimes j}\otimes q^{\otimes(N-1-j)},
\]
all but the two extreme blocks cancel in the difference of the threshold functions. The deficit is divided by \(N\) and the dimension is \(Nm^{N-1}\). The comparison above gives \(E_n=O(n^{-c'})\) for some \(c'>0\), by taking the largest \(N\) with \(Nm^N\le n\).

\section{The optimal exponent}\label{sec:power}

Put \(A_{\ast} = \alpha_{+} - 1\) and \(B_{\ast} = 1 - \alpha_{-}\), using \(\infty\) and \(1\), respectively, for absent intersections. Then \(\Phi > 0\) on \(\left( - B_{\ast},A_{\ast} \right)\). The upper intersection forces the catalyst to have large entropy. The lower one forces it to have a large entropy deficit relative to the uniform law. Adding the two constraints accounts for the sum \(a+b\) in Theorem~\ref{thm:rate}.

\subsection{Necessary dimension}
A tangency need not reverse an entropy inequality. We use cancellation at the zero itself and evaluate the transform a short distance off the real axis.

For \(x \in \Delta_{n}\) set \(F = J \ast \mu_{x}\), \(\varepsilon = \sup( - F)\), \(L = \log n\) and \(h_{x} = H(x)\). If a zero exists, \(\varepsilon > 0\) by strict positivity of the transform of a nonzero nonnegative function. At any zero \(u>-1\) of \(\Phi\) of multiplicity \(d\), the integral of \(\exp( - ut)F(t)\) vanishes. Put \(\tau = L^{- 2}\) and \(F_{-} = \max( - F,0)\). Then
\[
  2\int_{\mathbb{R}}\exp( - ut)F_{-}(t)dt \geq \left| {\Phi(u + \text{i }\tau)} \right|\left| {\sum_{i}x_{i}^{1 + u + \text{i }\tau}} \right| \geq cL^{- 2d}\sum_{i}x_{i}^{1 + u}.
\]
Indeed, the weighted integral of \(|F|\) is twice that of \(F_-\) and bounds the modulus of the perturbed transform. The factor involving \(\Phi\) is bounded below by a constant times \(\tau^{d}\). For \(- \log x_{i} > KL\) the total modulus of the terms is at most \(n^{1 - K(1 + u)}\). Choose \(K>\max(1,1/(1+u))\) so this is \(o\left( \min(1,n^{- u}) \right)\). The full sum of moduli is at least \(\min(1,n^{- u})\), while the remaining phases have absolute value at most \(K/L\).

At \(u = A_{\ast} < \infty\), \(F\) vanishes before \(- \log\max\limits_{i}x_{i}\). The integral without the factor two is at most \(\varepsilon\left( \max\limits_{i}x_{i} \right)^{u}/u\). Put \(Z = \sum_{i}x_{i}^{1 + u}\). Since \(\max\limits_{i}x_{i} \leq Z^{1/(1 + u)}\) and \(Z \geq \exp( - uh_{x})\) by Jensen's inequality, we obtain
\[
  h_{x} \geq a\log(1/\varepsilon) - O\left( \log L \right).
\]
At \(u = - B_{\ast}\) with \(B_{\ast} < 1\), use \(F_{-}(t) \leq \min(\varepsilon,mn\exp( - t))\) and split at \(\log(\frac{mn}{\varepsilon})\). The integral is \(O\left( (mn)^{B_{\ast}}\varepsilon^{1 - B_{\ast}} \right)\). Since \(\sum_{i}x_{i}^{1 - B_{\ast}} \geq \exp(B_{\ast}h_{x})\), this gives
\[
  L - h_{x} \geq b\log(1/\varepsilon) - O\left( \log L \right).
\]
The estimates are uniform in \(x\). For a missing zero use \(0 \leq h_{x} \leq L\). Adding at a minimizer of \(D_n\) gives \((a+b)\log(1/D_n)\le L+O(\log L)\) when \(a+b>0\). Since \(D_n\le E_n\), this proves the required upper bound on the exponent.

\subsection{Positive convolution multipliers}
For the converse we seek weights that make the convolution with \(J\) nonnegative and have exponential moments in both directions. These moments control the loss when the weights are truncated.

Turgut \cite{ref2} constructs positive polynomial multipliers. For a one-sided summable multiplier see also Davis \cite[Section 3]{davisnov}. The tail correction uses the geometric convolution series in the proof of the Ruzsa--Székely lemma, also used by Mattner and reproduced in \cite[Lemma 1]{ref9}. Here both exponential weights must survive that correction. For compactly supported noise see Fritz \cite[Theorem 1.1 and Remark 5.7]{ref10}.

\begin{lemma}\label{lem:series}
Suppose \(0 \leq l < 1 \leq U < \infty\), \(f(z) = \sum_{j \geq 0}f_{j}z^{j}\) has real coefficients, \(\sum\left| f_{j} \right|U^{j} < \infty\), and \(f > 0\) on \(\lbrack l,U\rbrack\). There are \(\eta > 0\) and a nonzero sequence \(c_{i} \geq 0\) such that, coefficientwise,
\[
  f \ast c \geq \eta|f| \ast c,\quad\sum_{i \geq 0}c_{i}U^{i} + \sum_{i < 0}c_{i}l^{i} < \infty,
\]
where \(|f|\) denotes the sequence of absolute coefficients. If \(l = 0\), omit negative indices, set \(c_{i} = 0\) there and, for any prescribed \(0 < \rho < 1/U\), require \(c_{i} \geq \rho^{i}\) for \(i \geq 0\).

\end{lemma}

\begin{proof} Choose \(\eta\) so that \(F = f - \eta|f|\) is positive on the interval. Truncate \(F = P + R\) so that \(\min P > 3\delta\) there and \(\sum\left| R_{j} \right|U^{j} < \delta\) for some \(\delta > 0\). Enlarge the interval to \(\lbrack l',U'\rbrack\) with \(P > 2\delta\), \(U' > U\) and \(0 < l' < l\) if \(l > 0\). For \(l = 0\) take \(l' = 0\) and \(U' < 1/\rho\).
We seek \(P \ast g \geq \delta g\). Set \(g_{0} = 1\) and prescribe \(g_{i - 1}/g_{i} = t_{i}\) with nondecreasing ratios, constant at \(l'\) far to the left and \(U'\) far to the right, with increments at most \(\varepsilon\). For \(l = 0\) set \(g_{i} = 0\) for \(i < 0\), \(t_{i} = 0\) for \(i \leq 0\), and use the recurrence for \(i > 0\) with positive ratios. Both tails are summable with the stated weights since \(l'/l < 1\) on the bilateral left tail and \(U/U' < 1\) on the right.

For \(g_{i} > 0\), replacing the factors of \(t_{i}\cdots t_{i - j + 1}\) one at a time by \(t_{i}\) gives
\[
  \left| {\frac{(P \ast g)_{i}}{g_{i}} - P\left( t_{i} \right)} \right| \leq \varepsilon\sum_{j = 2}^{\text{deg }P}\left| P_{j} \right|(U')^{j - 1}\frac{j(j - 1)}{2}.
\]
A product crossing the unilateral boundary contains \(t_{0} = 0\). Choose \(\varepsilon\) so the right side is below \(\delta\). This proves the claimed bound, including the zero part of the unilateral sequence.

Set \(c = g \ast \sum_{j \geq 0}\left( |R|/\delta \right)^{\ast j}\), starting with unit mass at zero. The weight \(\max(l^{i},U^{i})\) is submultiplicative in the bilateral case, and the unilateral weight is \(U^{i}\). The weighted norm of \(|R|/\delta\) is less than one. Convolution with the series therefore gives
\[
  F \ast c \geq \delta c - |R| \ast c = \delta g.
\]
For \(l = 0\) we have \(c_{i} \geq g_{i} \geq \rho^{i}\) on the nonnegative indices. \end{proof}

\begin{lemma}\label{lem:grid}
Let \(0 \leq B < 1\). Suppose \(J\) is continuous, vanishes on \(( - \infty,0\rbrack\), and \(\int_{0}^{\infty}\exp(Bt)(\left| {J(t)} \right|dt + \left| {dJ} \right|(t)) < \infty\), with \(\left| {dJ} \right|\) its variation measure. If its Laplace transform is positive on \(\lbrack - B,A\rbrack\) for \(0 < A < \infty\), there exist \(h > 0\) and nonzero nonnegative weights satisfying
\[
  \sum_{i \in {\mathbb{Z}}}c_{i}J(t - ih) \geq 0\quad(t \in {\mathbb{R}}),\quad\sum_{i < 0}c_{i}\exp( - Aih) + \sum_{i \geq 0}c_{i}\exp(Bih) < \infty.
\]
If positivity holds on \(\lbrack - B,\infty)\) and \(J > 0\) immediately to the right of zero, we can take \(c_{i} = 0\) for \(i < 0\) and \(c_{i} = m_{i}\exp( - ih)\) for positive integers \(m_{i}\) for \(i \geq 0\).
\end{lemma}

\begin{proof} Take \(b_{j}\) to be the minimum of \(J\) on \(\left\lbrack jh,(j + 1)h \right\rbrack\). The step function of minima approximates \(J\) in weighted \(L^{1}\) with error at most \(h\exp(Bh)\int\exp(Bt)\left| {dJ} \right|(t)\). Its transform is
\[
  \left( \int_{0}^{h}\exp( - ut)dt \right)\sum_{j \geq 0}b_{j}\exp( - ujh).
\]
In particular \(\sum |b_j|e^{Bjh}<\infty\). Uniform convergence on \(\lbrack - B,A\rbrack\) gives positivity for small \(h\). Apply Lemma~\ref{lem:series} with \(l = \exp( - Ah)\) and \(U = \exp(Bh)\). On cell \(j\) the desired convolution is bounded below by \((b \ast c)_{j}\).

For the half-line suppose \(J > 0\) on \((0,d)\). For \(h < d/8\) the step functions are uniformly positive on \(\lbrack d/4,d/2\rbrack\). Their negative parts start beyond \(3d/4\) and have uniformly bounded integrals. The positive contribution thus dominates uniformly for all large \(u\). Use compact convergence for the remaining interval. Since \(b_{0} = 0\) and \(b_{1} > 0\), dividing the series by \(z\) gives strict positivity on \(\lbrack 0,U\rbrack\).

In Lemma~\ref{lem:series} take \(e^{-h}<\rho<1/U\). Replace \(c_{i}\) by \(e^{-ih}\lfloor De^{ih}c_i\rfloor/D\). As \(\exp(ih)c_{i} \geq 1\), the relative error is at most \(1/D\). For \(D > \max(1,1/\eta)\) the coefficientwise margin preserves positivity wherever the absolute convolution is positive. Multiplying by \(D\) gives the required weights. \end{proof}

\subsection{Exact countable catalysts}
When the upper intersection is absent we can round the weights before truncation. We record the resulting criterion for finite inputs. It answers the equal-mass case at order one of Klimesh's question \cite[p.~22]{ref1}. For finite catalysts see \cite{ref1,ref2} and for the closure obtained by varying an input see \cite{ref3}.

Davis \cite{davisnov} obtained a positive multiplier criterion for Dirichlet series. The subsequent integer construction \cite[Sections 4--5]{davis} gives the same existence criterion even for countable inputs of finite entropy. Davis also characterizes the admissible power sums of the catalyst \cite[Section 2]{powers}.

\begin{corollary}\label{cor:exact}
A finite or countable catalyst exists if and only if
\[
  H_{\alpha}(p) < H_{\alpha}(q)\quad(1 \leq \alpha < \infty).
\]
In that case one can choose \(x\) with \(\sum_{i}x_{i}^{1 - \delta} < \infty\) for some \(0 < \delta < 1\).
\end{corollary}

\begin{proof}
If \(J \ast \mu_{x} \geq 0\), it is integrable and nonzero since its transform is \(\Phi\) times a strictly positive function on the nonnegative axis. Its transform is therefore strictly positive there, including at zero, even if \(H(x)\) is infinite. This gives the stated inequalities.

Conversely, those inequalities give \(\Phi > 0\) on \(\lbrack 0,\infty)\) and hence on \(\lbrack - B,\infty)\) for some small \(B > 0\). Cancel common entries. The largest remaining entry belongs to \(p\), by considering large orders. Translating the start of the support of \(J\) to zero gives the initial positivity of Lemma~\ref{lem:grid}. Both \(J\) and its derivative are \(O(e^{-t})\) at infinity. Take \(m_{i}\) copies of \(\exp( - ih)\) and normalize by their total mass. Normalization translates and rescales the convolution by a positive factor. The sum of powers of order \(1 - B\) is finite by the weighted bound. \end{proof}

\subsection{Truncation and dimension}
Fix \(0 < B < B_{\ast}\). If \(A_{\ast} < \infty\), take \(0 < A < A_{\ast}\) and the bilateral weights in Lemma~\ref{lem:grid}. Retain \(- T/A \leq ih \leq T/B\), losing \(O\left( \exp( - T) \right)\) mass by the weighted bounds. Translate the locations to \(s_{i} = T + T/A + ih\) and take \(\left\lfloor {c_{i}\exp(s_{i})} \right\rfloor\) copies of \(\exp( - s_{i})\). Rounding loses at most \(e^{-T}/(1-e^{-h})\) in total. Since \(J\) is bounded, the convolution is at least \(- O\left( \exp( - T) \right)\). Normalization translates it and divides by a mass bounded away from zero. The number of entries is at most
\[
  \exp(T + T/A)\sum_{ih \leq T/B}c_{i}\exp(ih) \leq C_{A,B}\exp(\left( 1 + 1/A + (1 - B)/B \right)T).
\]
If \(A_{\ast} = \infty\), the initial sign is positive after translating the start of the support to zero as in Corollary~\ref{cor:exact}. This translation only shifts the convolution. Use the integer multiplicities of Lemma~\ref{lem:grid} before truncation. Retaining \(ih \leq T/B\) loses \(O\left( \exp( - T) \right)\) mass and takes at most \(C_{B}\exp((1 - B)T/B)\) entries. This removes the cost of rounding at the left endpoint.

Allow a further factor \(m\) in dimension by Section~\ref{sec:deficit}. For a bound \(C'\exp(\lambda T)\) choose \(T = \log(n/C')/\lambda\). First take the lower limit as \(n\to\infty\) with these parameters fixed. Then let \(B \uparrow B_{\ast}\) and, when finite, \(A \uparrow A_{\ast}\). Since the error is \(O(e^{-T})\), the lower limit of \(-\log E_n/\log n\) is at least \(1/(a + b)\), including when it is infinite. This proves Theorem~\ref{thm:rate}.

\section{Sharp asymptotics at and above equal entropy}\label{sec:profile}

We prove Theorem~\ref{thm:log}. The first nonzero moment of the kernel gives a lower bound by integration against a nonnegative polynomial. The quadrature rule that makes this bound sharp also determines the limiting catalyst.

Write \(K = - J\), \(F = K \ast \mu_{x}\) and \(L = \log n\). Integrating the difference of the distribution functions of Section~\ref{sec:deficit} gives
\[
 \int_{\mathbb R} t^j K(t)\,dt
 =\frac{\mathbb E[(I_p+Z)^{j+1}]-\mathbb E[(I_q+Z)^{j+1}]}{j+1}
 \qquad(j\ge0).
\]
Thus the moments of \(K\) below order \(r\) vanish and the moment of order \(r\) is \(\Delta/k\). The binomial formula gives the same identities for \(F\) for each finite \(x\).

\subsection{The polynomial test}
Among degree-\(r\) polynomials with leading coefficient \(s\) and nonnegative on \(\lbrack 0,1\rbrack\), we seek one of least integral. Put \(w(t) = t^{a}(1 - t)^{b}\) and let \(\pi_{d}\) be the monic orthogonal polynomial of degree \(d\) for this weight on \(\lbrack 0,1\rbrack\). Set
\[
  P = w\pi_{d}^{2},\quad w(t)\pi_{d}(t) = \frac{( - 1)^{d}(d + a + b)!}{r!}\frac{d^{d}}{dt^{d}}\left\lbrack t^{d + a}(1 - t)^{d + b} \right\rbrack.
\]
The second identity follows by matching leading terms and integrating by parts against polynomials of degree below \(d\). Testing against \(\pi_{d}\) gives
\[
  \int_{0}^{1}P(t)dt = \frac{d!(d + a + b)!}{r!}\int_{0}^{1}t^{d + a}(1 - t)^{d + b}dt = B.
\]

For \(r \geq 1\) let \(Q\) be interpolatory quadrature for Lebesgue measure on the distinct zeros of \(P\) in \(\lbrack 0,1\rbrack\). These are the \(d\) simple interior zeros of \(\pi_{d}\) and the endpoints prescribed by \(w\): fewer interior sign changes would contradict orthogonality to the product of the corresponding linear factors. Division by \(w\pi_{d}\) proves exactness through degree \(r - 1\), since the quotient has degree below \(d\). The weights are positive. At an interior node \(z\) test with \(w(t)\left( \frac{\pi_{d}(t)}{t - z} \right)^{2}\). At an endpoint use \(\pi_{d}^{2}\) times the factor of \(w\) for the other endpoint, if present. Each test is nonnegative, vanishes at every other node and has degree at most \(r - 1\).

Write \(R = \mathbf{1}_{\lbrack 0,1\rbrack}dt - Q\). Then \(R(P) = B\) and \(R\left( t^{r} \right) = sB\). Every competing polynomial has the same remainder and nonnegative quadrature sum, proving minimality. For \(r = 0\) take \(P = 1\) and \(B=1\).

\subsection{Lower bound}
Put \(T = L + (k + 2)\log L\). The moment identities give
\[
  \int_{0}^{\infty}P(t/T)F(t)dt = |\Delta|/\left( kT^{r} \right).
\]
Both product distribution functions lie between \(1 - mn\exp( - t)\) and one. Since all roots lie in \(\lbrack 0,1\rbrack\), \(\left| {P(u)} \right| \leq u^{r}\) for \(u \geq 1\). The integral beyond \(T\) is therefore \(O\left( mn\exp( - T) \right) = o\left( T^{- r} \right)\) uniformly in \(x\). On \(\lbrack 0,T\rbrack\) use \(F \leq \sup F\) and \(P(t/T) \geq 0\). Thus \(TB\sup F \geq |\Delta|/\left( kT^{r} \right) - o\left( T^{- r} \right)\), giving \(\liminf L^{k}D_{n} \geq C\).

\subsection{The limiting density}\label{sub:density}
For \(r \geq 1\) define the Peano kernel and its normalization by
\[
  A(u) = R_{t}\left( \frac{(t - u)_{+}^{r - 1}}{(r - 1)!} \right),\quad f(u) = \frac{sr!}{B}A(u),
\]
where the truncated power for \(r = 1\) is \(\mathbf{1}_{t > u}\). Exactness gives \(A = 0\) off \(\lbrack 0,1\rbrack\), and Taylor's formula gives \(R(\varphi) = \int A\varphi^{(r)}\). For \(\varphi^{(r)} \geq 0\) interpolate at all nodes, matching derivatives as well at interior nodes. The Hermite remainder off the nodes is \(sP(t)\varphi^{(r)}(\xi)/r!\) for some \(\xi \in \lbrack 0,1\rbrack\), since the monic nodal product with these multiplicities is \(sP\). Hence \(sR(\varphi) \geq 0\). Taking arbitrary smooth nonnegative functions as \(\varphi^{(r)}\) shows \(sA \geq 0\) almost everywhere. Testing on \(t^{r}\) gives \(\int A = sB/r!\). Thus \(f\) is a probability density, and distributionally on the whole line
\[
  \frac{( - 1)^{r}\Delta}{k!}\partial^{r}f = CR \leq Cdt.
\]
For \(r = 0\) the inequality holds with \(f = \mathbf{1}_{\lbrack 0,1\rbrack}\). For \(k = 2\) the quadrature is a single mass at zero if \(\Delta > 0\) and at one otherwise. The corresponding densities on \((0,1)\) are \(2(1 - u)\) and \(2u\), respectively.

\subsection{Realization}
Push this law forward by \(u \mapsto \eta + (1 - 2\eta)u\) for \(0 < \eta < 1/2\), then convolve with a smooth probability density supported in \(( - \eta/2,\eta/2)\). The change of scale contributes one inverse factor of \(1-2\eta\) for the density and another for each of the \(r\) derivatives. The resulting density \(g\) satisfies \(( - 1)^{r}\Delta g^{(r)}/k! \leq \frac{C}{(1-2\eta)^k}\). For \(g_{L}(t) = g(t/L)/L\), Taylor expansion uniformly in \(t\) gives
\[
  \left( K \ast g_{L} \right)(t) = \frac{( - 1)^{r}\Delta}{k!L^{k}}g^{(r)}(t/L) + O_{g}\left( L^{- k - 1} \right),
\]
since \(\int|v|^{k}\left| {K(v)} \right|dv < \infty\).

Partition \(\left\lbrack \eta L/2,(1 - \eta/2)L \right\rbrack\) into \(O\left( L^{k + 3} \right)\) intervals of length at most \(L^{- k - 2}\). For each interval of mass \(b_{i}\) under \(g_{L}\), choose \(t_{i}\) in it and take \(\left\lfloor {b_{i}\exp(t_{i})} \right\rfloor\) entries of size \(\exp( - t_{i})\). Their number is at most \(\exp((1 - \eta/2)L)\). Moving mass within intervals costs \(O\left( L^{- k - 2} \right)\) in uniform convolution error since \(K\) is Lipschitz. Rounding loses at most \(O\left( L^{k + 3}\exp( - \eta L/2) \right)\) mass. Normalization translates the convolution and scales it by \(1 + o\left( L^{- k} \right)\). Hence \(\limsup L^{k}D_{n} \leq \frac{C}{(1-2\eta)^k}\). Let \(\eta \downarrow 0\) and use Section~\ref{sec:deficit}, since \(\log\left\lfloor {n/m} \right\rfloor \sim \log n\).

\subsection{Uniqueness}
Let \(\nu_{n}\) be the law of \(I_{x}/L\) along a feasible sequence of the stated cost. The bound \(\nu_{n}\left( (u,\infty) \right) \leq n^{1 - u}\) for \(u > 1\) gives tightness and puts every weak limit \(\nu\) on \(\lbrack 0,1\rbrack\). Along a convergent subsequence, for each smooth compactly supported \(\varphi\),
\[
  \int L^{k}F(Lt)\varphi(t)dt = L^{r}\int\int K(v)\varphi(u + v/L)dvd\nu_{n}(u) \rightarrow \frac{\Delta}{k!}\int\varphi^{(r)}d\nu
\]
by the moment identities. The Taylor remainder after multiplication by \(L^r\) is bounded by \(\|\varphi^{(k)}\|_\infty\int |v|^k|K(v)|\,dv/(k!L)\). Since \(\sup F \leq \operatorname{TV}(x,y)\), the distribution \(U = ( - 1)^{r}\Delta\partial^{r}\nu/k!\) satisfies \(U \leq Cdt\). The positive distribution \(Cdt-U\) is a locally finite measure, so \(U\) is a signed measure supported on \(\lbrack 0,1\rbrack\). The positive measure \(\lambda = C\mathbf{1}_{\lbrack 0,1\rbrack}dt - U\) satisfies
\[
  \lambda(P) = CB - |\Delta|/k = 0,
\]
using a smooth cutoff equal to one near \(\lbrack 0,1\rbrack\). For \(r = 0\) this gives \(\lambda = 0\) and the uniform law directly. Otherwise \(\lambda\) is supported on the nodes and agrees with \(Cdt\) on \(\lbrack 0,1\rbrack\) on polynomials of degree below \(r\). There are at most \(r\) nodes, so interpolation gives \(\lambda = CQ\). Thus \(\partial^{r}(\nu - fdt) = 0\). A distribution with vanishing \(r\)th derivative is polynomial for \(r \geq 1\), so compact support forces \(\nu = fdt\). This determines every subsequential limit.

Assign an arbitrary value to the information at a zero coordinate. Under \(x\), indices with \(y_{i}/x_{i}\) outside \(\lbrack 1/2,2\rbrack\) have mass at most \(2\left\| {x - y} \right\|_{1}\). Elsewhere the scaled information contents differ by at most \(\left( \log 2 \right)/L\). Changing the sampling law to \(y\) costs \(o(1)\) in total variation.

\end{document}